\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.12in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Bounded gaps between Goldbach primes for almost all even numbers},
  pdfauthor={Wren Aquila}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\PP}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\MS}{Matom\"aki and Shao}
\newcommand{\BST}{Bienvenu, Shao and Ter\"av\"ainen}

\DeclareMathOperator{\Bohr}{Bohr}
\numberwithin{equation}{section}

\title{Bounded gaps between Goldbach primes\\ for almost all even numbers}
\author{Wren Aquila}
\date{30 November 2026}

\begin{document}
\maketitle
\begin{abstract}
For each fixed \(m\ge2\) there is a finite \(H_m\) such that, for almost
every even \(N\), an interval of diameter at most \(H_m\) in \([N/9,N/2)\)
contains \(m\) primes \(p\) with \(N-p\) prime. In \([X,2X]\) almost every even \(N\)
admits at least \(X/(\log X)^{B_m}\) disjoint such sets. This establishes
the existence of Akeno's gap constant \(\Xi^*\). A separate argument
gives \(\Xi=0\) for his normalized gap. Both proofs use finite Ramsey
theory to match offsets in two prime clusters detected by a weighted
Maynard sieve. For fixed diameter we use the distinct intercepts allowed
by the sieve of \BST.
\end{abstract}

\section{The gap constants}

Write \(\PP\) for the primes and \(\PP(N)=\PP\cap(N-\PP)\) for the
Goldbach primes of an even integer \(N\). Products indexed by \(\ell\)
run over primes. Put
\[
 \mathfrak S(N)=\prod_{\ell\ {\rm prime}}
 \left(1-\frac{|\{0,N\}\bmod\ell|}{\ell}\right)
 \left(1-\frac1\ell\right)^{-2},
 \qquad
 G_{\epsilon}(N)=
 \min_{\substack{p,p'\in\PP(N)\\N^{1-\epsilon}<p'<p}}(p-p').
\]
The empty minimum is \(+\infty\). A property holds for \emph{almost all}
even \(N\) if \(o(X)\) even integers \(N\le X\) fail it. Akeno defines
\(\Xi\) as the infimum of the \(c\ge0\) for which \eqref{eq:Xi} holds
for every \(\epsilon,\varepsilon>0\), and \(\Xi^*\), if it exists, as
the infimum of the \(h\ge0\) for which \eqref{eq:Xistar} holds for
every \(\epsilon>0\) \cite[Definition~1.1]{ak}.
\begin{align}
 G_\epsilon(N)&\le(c+\varepsilon)\mathfrak S(N)^{-1}(\log N)^2
                   &&\text{for almost all even \(N\)},\label{eq:Xi}\\
 G_\epsilon(N)&\le h
                   &&\text{for almost all even \(N\)}.\label{eq:Xistar}
\end{align}

After Definition~1.1 Akeno writes, \textquotedblleft We hope to show that \(\Xi=0\), or
ultimately to establish the existence of \(\Xi^*\).\textquotedblright{}
He asks more specifically, \textquotedblleft Is it possible to establish the
existence of \(\Xi^*\), by considering (53) with
\(D=[0,1]\times[0,1]\)?\textquotedblright{} \cite[Question~5.5]{ak}.
Here (53) is Akeno's proposed sieve inequality. We prove existence by
matching the prime offsets of two separately sieved tuples.

\begin{theorem}[Fixed diameter]\label{thm:fixed}
Unconditionally, for every integer \(m\ge2\) there exist positive integers
\(H_m,B_m\) with the following property. As \(X\to\infty\), all but
\(o_m(X)\) even integers \(N\in[X,2X]\) admit at least
\(X/(\log X)^{B_m}\) pairwise disjoint \(m\)-element subsets of
\(\PP(N)\cap[N/9,N/2)\), each of diameter at most \(H_m\).
In particular \(\Xi^*\) exists and \(\Xi^*\le H_2\).
\end{theorem}

\begin{theorem}[Normalized gap]\label{thm:tight}
Unconditionally, for every integer \(m\ge2\) there is a positive integer
\(A_m\) such that for each \(d>0\) there are constants \(H=H(m,d)<\infty\)
and \(c=c(m,d)>0\) with the following property. For all sufficiently
large \(X\), all but at most \(dX\) even integers \(N\in[X,2X]\) admit at
least \(cX/(\log X)^{A_m}\) distinct \(m\)-element subsets of
\(\PP(N)\cap[N/9,N/2)\) of diameter at most \(H\).
In particular \(\Xi=0\).
\end{theorem}

The thresholds in \(X\) are ineffective because Siegel's theorem enters
through the Bombieri--Vinogradov estimates used in Matom\"aki--Shao's
Lemma~8.1 and in the applications of Maynard's sieve
\cite[Lemma~8.1 and Theorem~6.2]{ms} \cite[proof of Proposition~5.3]{bst}.
The diameter \(H_m\) is effective in principle. Our exceptional-set
bound in Theorem~\ref{thm:fixed} is qualitative.

Akeno proved \(\Xi\le 7(4+\sqrt{15})/72\) and records the
conjectural value \(\Xi^*=6\). For the gap constant
\(\Xi'\) obtained by dropping \(N^{1-\epsilon}<p'\), he records
\(\Xi'\le1/6\). His bounded-error theorem allows both the gap and the
error in each Goldbach sum to be at most \(56\,250\,000\). He gives
\(O_A(X/(\log X)^A)\) exceptions for every fixed \(A>0\) in both
the normalized and bounded-error theorems
\cite[\S1, Theorems~1.2--1.3 and Proposition~1.4]{ak}.
Allouch reduces the bounded-error constant to \(35\,910\) under his stated
extension of Akeno's sieve criterion to \(142\) shifts
\cite[Theorem~2]{allouch}.
In subsequent work Akeno obtains level of distribution \(1/6\) for
Goldbach primes for almost all even targets \cite[Theorem~1.1]{aklevel}.

Maynard's sieve detects many primes among the values of an admissible
tuple of linear forms. For a sufficiently large tuple of fixed admissible
shifts his short-interval theorem counts such clusters with roots in
\([x,x+y]\) for \(x^{7/12+\varepsilon}\le y\le x\)
\cite[Theorems~3.1 and~3.4]{may}. \MS\ obtained a Bohr-weighted version and used it
to represent large odd integers by three primes, each at the start of a
bounded cluster. Their Proposition~7.1 allows the offsets to be prescribed
before testing against a weight. In their Theorem~2.5 the prime subset is
selected after the weight is given
\cite[Theorems~1.1, 2.5, 6.2 and Proposition~7.1]{ms}. \BST\ allow distinct unit constant
terms in a common slope, with a nilsequence weight
\cite[Proposition~5.1]{bst}.

Quiroga uses the forms \(Wn+b+h_j\) with fixed differences \(h_i-h_j\),
together with the sieve estimate of Bienvenu, Shao and Ter\"av\"ainen and the
binary transference principle of Alsetri and Shao,
to obtain, for almost all even \(N\), a representation with one summand
in a bounded prime cluster \cite[Theorem~1.1, Lemmas~2.1--2.2, (5) and Propositions~3.1 and~5.1]{quiroga}.
His companion preprint allows finitely many
translates of the target and obtains a logarithmic saving of arbitrary
order in the exceptional set \cite[Theorem~1.1]{capture}.
The exact-target conclusion here asks for bases \(a+b=N\) and \(m\)
common shifts \(h\) for which \(a+h\) and \(b-h\) are both prime.

The additional step is a two-colour Ramsey argument on the \(m\)-subsets
of a fixed set of labels. Each \(k\)-tuple has some frequent \(m\)-subset
on each side of a smoothed convolution. Testing \emph{every} \(k\)-tuple
forces one \(m\)-subset to be frequent on both sides, with possibly
different containing tuples. A related use of a common prime gap along
arithmetic progressions appears in Pintz's Theorem~6 \cite{pintz}.
We transfer the resulting lower bound to integers by testing against the
large Fourier spectrum of the exceptional set, following the proof of
Matom\"aki--Shao's Theorem~2.3 \cite[\S4]{ms}. Binary versions of this transference
principle were given by Ter\"av\"ainen and by Alsetri and Shao
\cite[Proposition~2.1]{ter} \cite[Proposition~3.1]{as}.
Akeno remarks that a result similar to his bounded-error theorem could conceivably also be
obtained by the transference principle, or by the circle method with a
non-negative model \cite[\S1]{ak}.
Grimmelt and Ter\"av\"ainen also discuss this passage to two summands
in the setting of almost twin primes \cite[\S1]{grt}.

\section{Weighted estimates for one tuple}\label{sec:inputs}

Write \(e(u)=\exp(2\pi i u)\). A function on \(\Z\) has Fourier
complexity at most \(M\) if it is a sum of at most \(M\) functions
\(a e(\theta n)\) with \(|a|\le M\) and \(\theta\in\T=\mathbb R/\Z\).
In particular its absolute value is at most \(M^2\).
For an integer \(s\ge2\), a family \(\mathcal L\) of \(k\) integral
linear forms, and \(\rho>0\), write \(U_s(\mathcal L,\rho)\) for the
integers \(u\in[s,2s)\) such that at least \(m\) of the values \(L(u)\)
are prime and every prime factor of \(\prod_{L\in\mathcal L}L(u)\)
is at least \(s^\rho\). Our forms take positive values on this interval
once \(s\) is large. Put
\[
 W=\prod_{\ell\le w,\ \ell\ {\rm prime}}\ell,\qquad
 D_s=\left(\frac{\varphi(W)}{W}\log s\right)^k .
\]

\begin{proposition}[Two weighted cluster estimates]\label{prop:weight}
Fix an integer \(m\ge2\). In each of the two cases below there are an integer
\(k=k(m)\ge m\), a roughness exponent \(0<\rho<1/2\), and a constant
\(\delta>0\) depending only on \(m\). Let \(\chi\ge0\) on \(\Z\) have
Fourier complexity at most \(M\ge1\), and let \(z\) be an integer with \(|z|\le5s\).
Then
\begin{equation}
 D_s\!\sum_{u\in U_s(\mathcal L,\rho)}\!\chi(z-u)
 \ \ge\ \delta\left(\sum_{s\le u<2s}\chi(z-u)-\mathcal E_s\right)
 \label{eq:weighted}
\end{equation}
with the following choices.

\smallskip\noindent
\textup{(i)} Let \(1\le b\le W\), \((b,W)=1\), and
\(\mathcal L=\{W(u+h_i)+b:1\le i\le k\}\) for distinct integers
\(|h_i|<w/2\). One can take
\(k=\lceil\max\{C,\exp(4Cm)\}\rceil\), with \(C=C(1/8,1/8)\) from
\cite[Theorem~6.2]{ms}, and \(\rho\) at most half the sieve exponent in
that theorem. For \(s\ge s_0(m,M,w)\) one may take
\(\mathcal E_s=L_m M^2s/\sqrt w\), with \(L_m\) depending only on \(m\).

\smallskip\noindent
\textup{(ii)} Take \(k\) from \cite[Proposition~5.1]{bst} and
\(\rho=\min(1/4,\rho_{\rm B}/2)\), where \(\rho_{\rm B}>0\) is its
exponent. For \(0<\eta<1\), let \(w\ge w_0(m,M,\eta)\), \(w>2k\), and
\(\mathcal L=\{Wu+c_i:1\le i\le k\}\), where
\begin{equation}
 |c_i|\le3W,\qquad (c_i,W)=1,\qquad
           0<|c_i-c_j|<w\quad(i\ne j).                 \label{eq:units}
\end{equation}
For \(s\ge s_0(m,M,\eta,w)\) one may take \(\mathcal E_s=\eta s\).
Alternatively, under \eqref{eq:units} one may use the \(k,\rho\)
of \textup{(i)} and \(\mathcal E_s=L'_m M^2s/\sqrt w\) for \(w>2k+10\)
and \(s\ge s_0(m,M,w)\), as proved in Appendix~\ref{sec:alternative}.
In both parts the threshold is uniform in the indicated forms, the test
function and its translate.
\end{proposition}

\begin{proof}
Part (i) is Matom\"aki--Shao's Proposition~7.1. The choice of \(k\)
is made at the start of their \S9. The halving of the exponent at the
end of their proof of Proposition~7.2 changes roughness on a progression
to roughness on the original interval. Decreasing \(\rho\) only enlarges
\(U_s\).

For (ii) we apply the degree-one case of \cite[Proposition~5.1]{bst}.
We describe the test since that result sums over \(1\le u\le x\), and
requires a function taking values in \([0,1]\) with Lipschitz norm at
most one on its nilmanifold. Set \(x=2s\) and
\(\tau=\eta/(16M^2)\). On \(\T\) take the continuous piecewise linear
function \(\psi\) supported on \([1/3,2/3]\), equal to one on
\([(1+\tau)/3,(2-\tau)/3]\), and linear between these intervals.
The factor \(\psi(u/(3s))\) restricts the sum to \([s,2s)\). In the
sum over all integers in this interval, inserting the factor costs at
most \((2\tau s+2)M^2\le\eta s/2\) for sufficiently large \(s\).

Write \(\chi(v)=\sum_{\nu=1}^{h}a_\nu e(\theta_\nu v)\), \(h\le M\).
On \(\T^{h+1}\) use the nonnegative function
\[
 \Phi(\boldsymbol t,t_0)=\psi(t_0)
        \max\!\left(0,\operatorname{Re}\sum_{\nu=1}^{h}a_\nu e(t_\nu)\right).
\]
Along the affine orbit \(u\mapsto
((\theta_\nu(z-u))_{\nu\le h},u/(3s))\) its value is
\(\psi(u/(3s))\chi(z-u)\). For the standard torus basis the supremum
norm plus Lipschitz constant of \(\Phi\) is bounded by a number
\(L=L(M,\eta)\ge1\). Indeed the exponential sum has Lipschitz constant
at most \(2\pi M^2\) in the maximum metric, and \(\psi\) has slope at
most \(3/\tau\). Dividing by \(L\) gives a \([0,1]\)-valued sequence in
\(\Xi_1(\max(2,\lceil M\rceil+1),2)\) of \cite[Definition~2.9]{bst}.
The standard torus has a rational basis and the orbit is of degree one.
These bounds are independent of the frequencies and of \(z\).

Use accuracy \(\eta/(4L)\) in that proposition, first taking \(w\)
sufficiently large and then \(s\) large enough that \(3W\le\log(2s)\).
The \(c_i\) are distinct integers and each is coprime to \(W\), by
\eqref{eq:units}. The product of the local factors for these forms is
\begin{equation}
 \mathfrak S(\mathcal L)=
 \left(\frac W{\varphi(W)}\right)^k
 \prod_{\ell>w}\left(1-\frac{k}{\ell}\right)
                 \left(1-\frac1\ell\right)^{-k}
 \asymp_k \left(\frac W{\varphi(W)}\right)^k .          \label{eq:series}
\end{equation}
Indeed there are zero forbidden roots at primes \(\ell\le w\) and \(k\)
at every larger prime. Each factor of the last product is at most one
by Bernoulli's inequality and is \(1+O_k(\ell^{-2})\). Its product for
\(\ell>2k\) is positive, giving a uniform lower bound for the tail.
Write \(\xi(u)=\Phi((\theta_\nu(z-u))_\nu,u/(3s))/L\). Let \(\mathcal U\)
be the roots \(1\le u\le2s\) with at least \(m\) prime values and all
prime factors of the product \(>(2s)^{\rho_{\rm B}}\). The proposition gives
\[
 \sum_{u\in\mathcal U}\xi(u)
 \gg_m \frac{\mathfrak S(\mathcal L)}{(\log(2s))^k}
       \left(\sum_{1\le u\le2s}\xi(u)-\frac{\eta}{4L}\,2s\right).
\]
Every \(u\in\mathcal U\) with \(\xi(u)>0\) lies in \(U_s(\mathcal L,\rho)\).
Restoring the
factor \(L\) makes the additive error \(\eta s/2\). Since
\(0\le\psi\le1\) and \(\log(2s)\le2\log s\), the endpoint estimate and
\eqref{eq:series} give \eqref{eq:weighted}.
\end{proof}

The two choices of \(k\) may be used independently. For (ii), the
proof of \cite[Proposition~5.3]{bst} uses
\cite[Proposition~6.1]{bst} with \(\theta=1/10\) and prime-density
parameter \(1/2\). Its sieve guarantees at least \(\log k/(2C(1/10))\)
primes. Thus a sufficiently large effectively computable \(k\) in terms
of \(m\) suffices, before any choice of \(\eta,M,w\).

\section{Offsets and local conditions}\label{sec:offsets}

In each application take \(k,\rho,\delta\) from the corresponding part
of Proposition~\ref{prop:weight}. Let \(t=R_m(k,k)\), the least integer
such that every two-colouring of the \(m\)-subsets of a \(t\)-element
set has a \(k\)-element subset all of whose \(m\)-subsets have the same
colour. The finite Ramsey theorem gives \(t<\infty\)
\cite[Theorem~B]{ramsey}. Use the labels \(V=\{1,\ldots,t\}\).
We shall need two ways of assigning a positive offset \(v_j\) to \(j\in V\).
In both, for each even class \(r\bmod W\) we choose
\(1\le b_+,b_-\le W\) with \(b_++b_-\equiv r\bmod W\) and consider
\begin{equation}
 L_j^+(u)=Wu+b_++v_j,\qquad L_j^-(u)=Wu+b_--v_j .
 \label{eq:forms}
\end{equation}

For Theorem~\ref{thm:tight} take \(v_j=Wj\) and \(w>2t\).
Choose \(b_+\) and \(b_-\) to be units. Locally this requires
\(b_+\not\equiv0,r\bmod\ell\) for every \(\ell\mid W\), which is
possible at \(2\) by evenness and at odd primes since at most two classes
are excluded. The Chinese remainder theorem gives the required residues.
The resulting diameter is at most \(Wt\).

For Theorem~\ref{thm:fixed} take instead
\begin{equation}
                v_j=30j^2,\qquad H_m=30t^2.                 \label{eq:offsets}
\end{equation}
We use Akeno's quadratic-residue construction for Goldbach-admissible
tuples \cite[Lemmas~5.7--5.8 and (60)]{ak}. The factor \(30\) makes all
our offsets coincide at the three smallest primes. We give the local
argument for these particular offsets.

\begin{lemma}\label{lem:crt}
Let \(t\ge1\) be an integer, \(v_j=30j^2\) for \(1\le j\le t\), and \(w\ge5\).
For every even class \(r\bmod W\) one can choose \(b_+,b_-\) as in
\eqref{eq:forms} so that
\[
        (b_++v_j,W)=(b_--v_j,W)=1\qquad(1\le j\le t).
\]
\end{lemma}
\begin{proof}
Write \(x=b_+\bmod\ell\). We must avoid both \(-v_j\) and \(r-v_j\).
For \(\ell=2,3,5\) these are \(0,r\), which may be avoided as above.
At \(\ell\ge7\), let \(\chi_\ell\) be the quadratic character of
\(\mathbb F_\ell\), extended by zero, and put
\(\sigma=-\chi_\ell(-30)\). The set
\(C=\{x\in\mathbb F_\ell^\times:\chi_\ell(x)=\sigma\}\) avoids all
\(-v_j\), including those congruent to zero. It suffices to take
\(x,x-r\in C\). For \(r=0\bmod\ell\) any element of \(C\) works.
Otherwise expansion of the indicators away from \(0,r\) gives
\[
 \#\{x:x,x-r\in C\}
 =\tfrac14\bigl(\ell-3-\sigma(\chi_\ell(r)+\chi_\ell(-r))\bigr)
 \ \ge\ (\ell-5)/4>0 .
\]
Here \(\sum_x\chi_\ell(x(x-r))=-1\), since \(y^2=x(x-r)\) is
equivalent to \((2x-r-2y)(2x-r+2y)=r^2\) and has \(\ell-1\)
solutions. This is the character count in Akeno's (60).
Combine the choices of \(x\) by the Chinese remainder theorem, and take
\(b_-\equiv r-b_+\bmod W\).
\end{proof}

If \(w>2H_m+10\), with \(W\ge H_m\), then
\(\lvert b_\pm\pm v_j\rvert\le W+H_m\le 3W\). On either side
the intercepts differ by \(v_i-v_j\) up to sign, with
\(0<|v_i-v_j|<w\) for \(i\ne j\). Lemma~\ref{lem:crt} therefore
verifies every condition of \eqref{eq:units} for every \(k\)-subset.

\begin{remark}
Quiroga's primorial choice \(v_j=(j-1)\prod_{\ell\le2t}\ell\) also
satisfies the unit conditions in Lemma~\ref{lem:crt}. For \(\ell>2t\) at
most \(2t\) classes are excluded, and at smaller primes all offsets
vanish \cite[Lemmas~2.1--2.2]{quiroga}.
Any Goldbach-admissible \(t\)-tuple in Akeno's Definition~5.6 can be
used here after translation. Its least possible diameter is his \(H(t)\).
He proves \(H(t)\le(15t/4)^2+O(t)\) and \(H(t)\gg t^{4/3}\), and
asks for the limiting logarithmic exponent
\cite[Lemmas~5.7--5.8, Proposition~5.11 and Question~5.12]{ak}.
For \(t=142\) Allouch gives \(3570\le H(142)\le35\,910\)
\cite[Proposition~3 and Remark~5]{allouch}.
\end{remark}

\section{A common set of offsets on the two sides}\label{sec:alignment}

Fix one of the two choices in Section~\ref{sec:offsets}, with its own
\(k,\rho,\delta,t\). For a large integer \(n\) set \(g=10n\),
\(G=\Z/g\Z\), and identify \(G\) with \(\{1,\ldots,g\}\).
We work with compressed targets \(T\) in the range
\begin{equation}
       6n\le T\le7n,\qquad N=WT+b_++b_- .                 \label{eq:target}
\end{equation}
For functions on \(G\) we use
\[
  \widehat f(\xi)=\E_{u\in G} f(u)e(-\xi u/g),\qquad
  f*h(z)=\E_{u\in G} f(u)h(z-u),\qquad
  \E_{u\in G}=\frac1g\sum_{u\in G}.
\]
Norms on the Fourier side use counting measure. The two intervals for
the roots and the corresponding interior bands for the tests are
\[
\begin{array}{c|c|c|c}
 &s_\pm&I_\pm=[s_\pm,2s_\pm)&Z_\pm\\ \hline
 +&n &[n,2n) &[5n/4,7n/4]\\
 -&3n &[3n,6n)&[17n/4,23n/4].
\end{array}
\]
All intervals in sums and counts are intersected with \(\Z\).
For \(K\in\binom Vk\) and \(F\in\binom Km\), define \(f_{K,F}^\pm\)
on \(G\) to have the constant value
\[
                       D=D_g=\left(\frac{\varphi(W)}{W}\log g\right)^k
\]
on those \(u\in I_\pm\) for which every \(L_j^\pm(u)\), \(j\in K\), has
all prime factors at least \(s_\pm^\rho\), and \(L_j^\pm(u)\) is prime
for every \(j\in F\). The function is zero elsewhere. Indices outside
\(F\) may also give primes.

\subsection{Restriction and the test function}
For each \(K\) and sign put \(\mathcal L=\{L_j^\pm:j\in K\}\).
No form vanishes modulo a prime of \(W\). At a prime \(\ell>w\)
the leading coefficient is invertible and the intercepts are distinct
modulo \(\ell\). For \(v_j=30j^2\) this follows from
\(|v_i-v_j|<w\), and for \(v_j=Wj\) it follows from
\(\ell\nmid W\) and \(0<|i-j|<w\). Thus the forms are admissible
and \eqref{eq:series} gives the upper bound
\(\mathfrak S(\mathcal L)\le(W/\varphi(W))^k\) in both cases.
All coefficients have absolute value at most \(g\) when \(n\) is
sufficiently large after \(W,t\). Also \(s_\pm^\rho\ge g^{\rho/2}\)
for \(n\ge10\). Hence the height \(D\) is at most
\((\log g)^k/\mathfrak S(\mathcal L)\) on the required rough support.
Matom\"aki--Shao's restriction estimate, which uses the enveloping sieve
of Green and Tao, now gives
\begin{equation}
       \|\widehat f_{K,F}^{\,\pm}\|_{5/2}
       \le C_m:=K_{\rm res}(k,\rho/2)^{2/5}.              \label{eq:restriction}
\end{equation}
Here \(K_{\rm res}\) bounds the \emph{sum} of the \(5/2\)-powers in
\cite[Proposition~5.1]{ms}, and is uniform in \(W,K,F\).
See also \cite[Propositions~3.1 and~4.2]{gt}.

Let \(\mathcal J\) consist of all triples \((K_+,K_-,F)\) with
\(K_\pm\in\binom Vk\) and \(F\in\binom{K_+\cap K_-}{m}\), and set
\begin{equation}
       J=|\mathcal J|,\qquad
       B(T)=\sum_{\mathcal J}(f^+_{K_+,F}*f^-_{K_-,F})(T).
       \label{eq:exactB}
\end{equation}
In particular \(J\) depends only on \(m\). Fix \(0<d_0<1\).
We shall bound the size of the set on which \(B\) is small by testing
against any \(E\subset[6n,7n]\) with \(|E|\ge d_0n\).
Put \(e_E=\ind_E\) and form the frequency set
\[
       \Omega=\{\xi\in G:|\widehat e_E(\xi)|\ge\lambda\}\cup\{1\}.
\]
Parseval gives \(\sum_\xi|\widehat e_E(\xi)|^2=|E|/g\le1\), so
\(1\le|\Omega|\le R:=1+\lceil\lambda^{-2}\rceil\).

We record the uniform choices before using \(E\). Put
\(a=\delta/(2\binom{k}{m})\), reducing \(\delta\) to at most one if
necessary. Choose \(0<\lambda<1\) and \(0<\alpha<1/100\) such that
\begin{equation}
       JC_m^2(60\alpha+2\lambda^{3/5})<a^2d_0/1000 .
       \label{eq:small}
\end{equation}
For \(\Bohr(\Omega,\alpha)=
\{u:\|\xi u/g\|_{\T}\le\alpha\ \text{for all }\xi\in\Omega\}\),
take the smooth cutoff \(\chi=\chi_{\Omega,\alpha}\) of
\cite[Definition~2.1]{ms}. It is nonnegative and even. Its periodic
extension to \(\Z\) has Fourier complexity at most \(M=M(R,\alpha)\)
by the remark after \cite[Definition~2.4]{ms}. Indeed it is a product
of \(|\Omega|\) trigonometric polynomials of degree
\(\lceil4/\alpha\rceil^{2|\Omega|}\) with bounded coefficients.
Write \(\mu=\E_G\chi\) and \(\mu_0=(\alpha/2)^R\).
By \cite[Lemma~3.1]{ms}, \(\mu\ge(\alpha/2)^{|\Omega|}\ge\mu_0\), and
outside \(\Bohr(\Omega,2\alpha)\),
\begin{equation}
 0\le\chi(u)\le(\alpha^2/8)^{|\Omega|}
 =(\alpha/2)^{|\Omega|}(\alpha/4)^{|\Omega|}\le\alpha\mu/4 .
 \label{eq:tail}
\end{equation}
For \(v(\xi)=\widehat\chi(\xi)/\mu\) we have \(|v|\le1\).
When \(\xi\in\Omega\), the difference \(|1-e(-\xi u/g)|\) is at most
\(4\pi\alpha\) inside the larger Bohr set and at most two outside.
Averaging against \(\chi/\mu\) yields
\begin{equation}
                  |1-v(\xi)|\le30\alpha\qquad(\xi\in\Omega).
                  \label{eq:multiplier}
\end{equation}
Also \(1\in\Omega\), so that this Bohr set lies within circular distance
\(2\alpha g<n/5\) of zero. Every \(z\in Z_\pm\) is at distance at
least \(n/4\) from the endpoints of \(I_\pm\). Consequently
\begin{equation}
       \sum_{u\in I_\pm}\chi(z-u)\ \ge\ (1-\alpha)g\mu
                         \qquad(z\in Z_\pm).                \label{eq:mass}
\end{equation}

\subsection{Matching the labels}
Choose \(\eta=\mu_0/8\). Enlarge \(L_m\) to cover \(L'_m\) if using
the quantitative alternative. Take \(w\) large enough to satisfy both
the local conditions and the analytic error bounds. Explicitly, impose
\begin{equation}
  w>2(30t^2)+10,\qquad W\ge30t^2,\qquad
  L_m M^2/\sqrt w\le\mu_0/8,                              \label{eq:wsize}
\end{equation}
and in the fixed-offset case also \(w\ge w_0(m,M,\eta)\) from
Proposition~\ref{prop:weight}(ii). In particular \(w>2H_m+10\) in
that case. Now fix \(W\), choose the residues for the target class, and
take \(n\) sufficiently large in terms of the preceding parameters.
Although \(\chi\) is determined by \(E\) on this particular group,
only \(M\) and \(\mu_0\) entered these choices. The same thresholds work
for every such \(E\) and every residue class.

Set \(u_{K,F}^\pm=f_{K,F}^\pm*\chi/\mu\). We claim that for each
\(K\in\binom Vk\), either sign, and every integer \(z\in Z_\pm\),
\begin{equation}
             \sum_{F\in\binom Km}u_{K,F}^\pm(z)\ge\delta/2.
             \label{eq:onetuple}
\end{equation}
Indeed a root counted by \(U_{s_\pm}(\mathcal L,\rho)\) contributes to at
least one summand. We have \(D\ge D_{s_\pm}\) and \(|z|\le5s_\pm\).
By \eqref{eq:wsize} the error in \eqref{eq:weighted} is at most
\(g\mu_0/8\) in either case. Apply \eqref{eq:weighted} and
\eqref{eq:mass}, then divide by \(g\mu\). Since \(\alpha<1/100<1/4\),
the resulting lower bound implies \eqref{eq:onetuple}.

For the reflected forms in part (i) one can also use exclusively
positive shifts. With \(h=t+1\),
\[
             W(y-j)+b_-=W((y-h)+(h-j))+b_- ,
             \qquad 1\le h-j\le t<w/2 .
\]
Apply (i) at \(y'=y-h\) with test centre \(z-h\), which satisfies
\(|z-h|\le5s_-\) throughout \(Z_-\) for large \(n\). The resulting
interval for \(y\) is \([s_-+h,2s_-+h)\). On returning to \(I_-\)
we lose at most \(hM^2\) from the sum over roots, and at most \(2hM^2\)
from the sum over all integers. Even after the former is multiplied by
\(D_{s_-}\), the total error is \(O_m(hM^2(1+D_{s_-}))=o(g\mu_0)\)
with the preceding parameters fixed. Thus the same lower bound holds
with this choice of shifts.

Fix \(z_+\in Z_+\), \(z_-\in Z_-\). Call an \(m\)-set \(F\subset V\)
present on the plus side if \(u^+_{K,F}(z_+)\ge a\) for some
\(K\supset F\) of size \(k\), and use the analogous definition on the
minus side. By \eqref{eq:onetuple}, every \(k\)-set contains a present
\(m\)-set on each side. Suppose that no \(F\) is present on both.
Colour every \(F\) by a side on which it fails to be present, choosing
either colour if both are possible. The definition of \(t\) gives a
monochromatic \(k\)-set \(K_0\). Every \(m\)-subset of \(K_0\) then
fails on the side of that colour, contradicting \eqref{eq:onetuple}
for \(K_0\). Thus some \(F\) has witnesses \(K_+,K_-\), which can be
different. Their triple occurs in \(\mathcal J\), so
\begin{equation}
 \sum_{\mathcal J}u^+_{K_+,F}(z_+)\,u^-_{K_-,F}(z_-)\ge a^2 .
 \label{eq:alignment}
\end{equation}
The witnesses may depend on both points. The sum in
\eqref{eq:alignment} includes them for every pair of points.

Let \(B_{\rm sm}\) be \eqref{eq:exactB} with \(u^\pm\) in place of
\(f^\pm\). For \(6n\le T\le7n\), every \(z_+\in Z_+\) has
\(T-z_+\in Z_-\). There are at least \(g/25\) choices of the integer
\(z_+\) for large \(n\). Averaging \eqref{eq:alignment} over these
choices in the normalized convolution and using nonnegativity gives
\begin{equation}
            B_{\rm sm}(T)\ge a^2/25\qquad(6n\le T\le7n).
            \label{eq:smooth}
\end{equation}

\subsection{Removing the cutoff}
For one triple write \(f^\pm=f^\pm_{K_\pm,F}\). Parseval and the
convolution identity bound its contribution to
\(\big|\E_G e_E(B-B_{\rm sm})\big|\) by
\[
      \sum_{\xi\in G}|\widehat e_E(\xi)\widehat f^+(\xi)
                    \widehat f^-(\xi)|\,|1-v(\xi)^2|.
\]
On \(\Omega\), \eqref{eq:multiplier} gives \(|1-v^2|\le60\alpha\).
Apply H\"older with exponents \(5,5/2,5/2\), using
\(\|\widehat e_E\|_5\le\|\widehat e_E\|_2\le1\) and
\eqref{eq:restriction}. The contribution is at most \(60\alpha C_m^2\).
On the complement, \(|1-v^2|\le2\) and
\[
     \sum_{\xi\notin\Omega}|\widehat e_E(\xi)|^5
       \le\lambda^3\sum_\xi|\widehat e_E(\xi)|^2\le\lambda^3 .
\]
The same H\"older estimate gives at most \(2\lambda^{3/5}C_m^2\).
Summing over all \(J\) triples and using \eqref{eq:small} and
\eqref{eq:smooth}, we get
\begin{equation}
 \E_G e_E B\ \ge\ \frac{a^2}{25}\frac{|E|}{g}
                     -\frac{a^2d_0}{1000}
       \ \ge\ \frac{a^2}{50}\frac{|E|}{g},               \label{eq:test}
\end{equation}
where the last inequality uses \(|E|/g\ge d_0/10\).
Take \(E=\{T\in[6n,7n]:B(T)<a^2/100\}\). If \(|E|\ge d_0n\),
then \eqref{eq:test} contradicts this definition. Hence
\begin{equation}
     B(T)\ge a^2/100\quad\text{for all but fewer than \(d_0n\)
     integers \(T\in[6n,7n]\).}                            \label{eq:good}
\end{equation}

\section{Counting clusters on the original targets}\label{sec:count}

In \eqref{eq:exactB} a contributing pair of roots has
\(x\in I_+\), \(y\in I_-\) and \(x+y\equiv T\bmod g\).
Since \(4n\le x+y<8n<g\) and \(T\in[6n,7n]\), this congruence is an
equality of integers. For the common labels \(j\in F\) we therefore have
\begin{equation}
 \begin{split}
        p_j&=Wx+b_++v_j,\qquad q_j=Wy+b_--v_j,\\
        p_j,q_j&\in\PP,\qquad p_j+q_j=W(x+y)+b_++b_-=N .
 \end{split}                                                \label{eq:pairs}
\end{equation}
In each construction \(v_j\) increases with \(j\). The diameter of the
set \(\{p_j:j\in F\}\) is at most \(\max_jv_j-\min_jv_j\).
Also \(Wn\le p_j\le 2Wn+W+\max_jv_j\) and
\(6Wn\le N\le7Wn+2W\). For sufficiently large \(n\) with \(W,t\)
fixed these inequalities imply \(N/9\le p_j<N/2\).

Each contributing pair for one triple contributes exactly \(D^2/g\)
to \(B(T)\). For a given triple and an unordered set of first primes,
its least member is \(Wx+b_++v_{\min F}\), which determines \(x\),
and hence \(y=T-x\). An unordered set can therefore be counted at
most \(J\) times. By \eqref{eq:good}, each surviving \(T\) gives at least
\begin{equation}
    \frac{a^2g}{100JD^2}
    =\frac{a^2}{100J}
        \left(\frac{W}{\varphi(W)}\right)^{2k}
        \frac{g}{(\log g)^{2k}}                           \label{eq:count}
\end{equation}
distinct \(m\)-sets. Both the exclusion of wraparound and the
multiplicity bound use the same target for every \(j\in F\).

We now cover a dyadic interval by the ranges \eqref{eq:target}.
Put \(U=X/W\). In each even residue class \(r\bmod W\) the compressed
targets \(T=(N-b_+-b_-)/W\) for \(X\le N\le2X\) lie in
\([U-2,2U]\). Put \(n_i=\lfloor(9/8)^iU/7\rfloor\) for
\(0\le i\le6\). For sufficiently large \(U\), we have
\(6n_0\le U-2\), \(7n_6\ge2U\) and \(6n_{i+1}\le7n_i\).
These follow from \((9/8)^6>2\) and \(6(9/8)<7\), with room for the
integer parts. Thus the seven intervals \([6n_i,7n_i]\) cover all the
targets in question. For large \(U\), each has \(U/10\le n_i\le U/3\).
Summing \eqref{eq:good} over the cover and the \(W/2\) even residue
classes costs at most \(C_0d_0X\) exceptions, with \(C_0=2\).
Since \(g=10n_i\ge X/W\) and \(\log g\le2\log X\),
\eqref{eq:count} gives at least
\begin{equation}
  c_0(m,W)\frac{X}{(\log X)^{2k}}\quad\text{distinct sets},\qquad
  c_0(m,W)=\frac{a^2}{100J\,4^k W}
                \left(\frac{W}{\varphi(W)}\right)^{2k},    \label{eq:dyad}
\end{equation}
for each remaining target. In particular the factor \(1/W\) from
compressing the target interval enters the lower bound.

\begin{proof}[Proof of Theorem~\ref{thm:tight}]
Use Proposition~\ref{prop:weight}(i) and \(v_j=Wj\). Given \(d>0\),
take \(d_0=\min(1/2,d/(2C_0))\) and choose \(W=W(m,d_0)\) as in
\eqref{eq:wsize}. Formula~\eqref{eq:dyad} proves the assertion with
\(H(m,d)=Wt\), \(c(m,d)=c_0(m,W)\) and \(A_m=2k\).

More generally, let \(\gamma(X)\) and \(v(X)\) be any positive functions
tending to infinity. For each fixed \(d>0\), eventually
\(\gamma(X)\ge H(m,d)\) and \(v(X)c(m,d)\ge1\). Thus the exceptional
fraction for diameter \(\gamma(X)\) and count
\(X/(v(X)(\log X)^{A_m})\) has upper limit at most \(d\).
Letting \(d\downarrow0\) gives \(o(X)\) exceptions.

For \(m=2\) take \(\gamma(X)=\sqrt{\log X}\) and \(v(X)=\log X\).
For even \(N\), the factors of \(\mathfrak S(N)\) at primes
\(\ell\nmid N\) are at most one. At the other primes one finds
\[
 \mathfrak S(N)\le\frac N{\varphi(N)}
 \le\zeta(2)\prod_{\ell\mid N}(1+1/\ell)
 \le\zeta(2)\sum_{d\mid N}\frac1d
 \le\zeta(2)(1+\log N).
\]
The second inequality uses \(\prod_\ell(1-\ell^{-2})^{-1}=\zeta(2)\).
Hence for every \(\varepsilon>0\), eventually
\(\gamma(X)\le\varepsilon(\log N)^2/\mathfrak S(N)\) uniformly on
\([X,2X]\). For every fixed \(\epsilon>0\), also \(N/9>N^{1-\epsilon}\)
eventually. The pair supplied by the theorem therefore satisfies
\eqref{eq:Xi} with \(c=0\) outside \(o(X)\) even integers in the dyad.
To pass to \(N\le X\), use the intervals \([X/2^{i+1},X/2^i]\).
Above a fixed threshold their error bounds sum to at most any prescribed
multiple of \(X\), and the initial segment below twice the threshold
has bounded size. This proves \(\Xi=0\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fixed}]
Use Proposition~\ref{prop:weight}(ii) and \eqref{eq:offsets}.
The integer \(H_m=30R_m(k,k)^2\) was fixed in terms of \(m\) before
\(d_0\). For any fixed \(d_0\), every set counted by \eqref{eq:dyad} has
diameter at most this same \(H_m\). A prime \(p\) can belong to at most
\(\binom{2H_m}{m-1}\) such sets, since every other member must lie
in \([p-H_m,p+H_m]\setminus\{p\}\). Greedily keep one set and
remove all sets meeting it. Each step removes at most
\(m\binom{2H_m}{m-1}\) sets, including the one kept. We obtain at least
\(c_1(m,W)X/(\log X)^{2k}\) pairwise disjoint sets.

For fixed \(d_0\) the number \(c_1(m,W(m,d_0))\) is positive, so this
bound exceeds \(X/(\log X)^{2k+1}\) for all sufficiently large \(X\).
Take \(B_m=2k+1\). The property with \(H_m,B_m\) is independent of
\(d_0\), while the upper limit of its exceptional count divided by \(X\)
is at most \(C_0d_0\) for every \(0<d_0<1\). This upper limit is zero.
For \(m=2\) the size bound on the smaller prime and the same dyadic
summation used above give \(G_\epsilon(N)\le H_2\) for almost all even
\(N\), for every \(\epsilon>0\). At a finite bound \(h\) the condition
in \eqref{eq:Xistar} is equivalent to the one with \(\lfloor h\rfloor\),
since prime differences are integral. The admissible bounds therefore
have a least integer, and \(\Xi^*\le H_2\).
\end{proof}

\clearpage
\appendix
\section{The dependence on the small-prime cutoff}\label{sec:alternative}

There is also a direct proof of Proposition~\ref{prop:weight}(ii) giving
\(\mathcal E_s\ll_m M^2s/\sqrt w\) for \(w>2k+10\), with the choice of
\(k\) and the halved sieve exponent of part (i). We give the changes to
the progression argument of \MS\ \cite[Lemma~7.4 and \S9]{ms}.

Take \(Q\le(\log s)^B\) from their Lemma~3.2 with their choice of \(A=A(k)\)
and \(B=B(A,M)\). Let \(\mathcal C\) be the classes \(a\bmod Q\) where
\((Wa+c_i,Q)=1\) for all \(i\). At \(\ell\mid Q\) there are zero
excluded residues modulo \(\ell\) if \(\ell\mid W\), and \(k\) otherwise.
Thus \(|\mathcal C|/Q=\prod_{\ell\mid Q,\,\ell>w}(1-k/\ell)\).
On each allowed class use \(4Q\le a<5Q\), \(x=\lfloor s/Q\rfloor\),
\(\omega_u=\chi(z-Qu-a)\), and \(L_i(u)=WQu+Wa+c_i\).
The lift makes both coefficients positive and at most \(x^{1/8}\) for
large \(s\), when also \(k\le(\log x)^{1/8}\). The new singular series is exactly
\(\mathfrak S(\mathcal L)Q/|\mathcal C|\) by the same local count as
\eqref{eq:series}, so the forms are admissible.

The weight-distribution estimates (9.1) and (9.3) of \cite{ms} are
uniform in this lift of \(a\). Each Fourier coefficient of the weight
is multiplied by a phase \(e(\theta(z-a))\) of modulus one, independently
of the forms. For (9.2) fix one \(i\). With their frequency
\((Wb/q+\beta)Q\), substitution of \(P=L_i(u)\) gives
\[
 e((Wb/q+\beta)Qu)=
 e((b/q+\beta/W)P)\,e(-(b/q+\beta/W)(Wa+c_i)).
\]
The prime sum and its ordinary main term have the same constant factor.
An eligible class \(u\equiv v\bmod r\) maps to the unit class
\(WQv+Wa+c_i\bmod WQr\) already covered by the maximum in \cite[\S9.2]{ms}.
Replacing the image endpoints by \(WQx,2WQx\) costs in total
\(O_{m,M,w}(x^{1/8}(WQ+1)(\log x)^{O(1)})=O(x^{1/2})\).
Their Lemma~8.1 applies for \(q\mid Q\). For \(q\nmid Q\), their
Lemmas~8.3 and~8.5 apply with \(q/(q,(QW)^2)>(\log s)^A/W^2\).
In particular the phase accuracy for Lemma~8.5 at modulus \(QW\)
follows before rounding the bounds in (9.6). Terms with
\(|\beta|\le 1/(Qx(\log x)^{111k^2})\) allow \(\beta=0\) at the
error of (9.2), by \(|e(v)-1|\le2\pi|v|\) and summing the trivial
progression counts. Otherwise Lemma~3.2 gives
\[
 q\ll W(\log s)^{100B+111k^2},\qquad
 \frac{|\beta|}{W}\le\frac{(\log s)^{100B}}{qs}
 <\frac{1}{4q^2(QW)^2(\log(QWx))^{3200k^2}}
\]
for sufficiently large \(s\), since \(Q,q,W\) in this last case are
bounded by powers of \(\log s\). Thus the proof of (9.2) works for each
intercept separately. Its \(r=1\) term gives (9.4) and hence the prime
density (6.1) when the total weight is at least \(x/w^{10}\). The
summation following (9.4) verifies Hypothesis~6.1(2) in that case.

Apply \cite[Theorem~6.2]{ms} as in their Proposition~7.2 with
\(\alpha=\theta=1/8\) and density parameter \(1/2\). The case
\(\sum_{x\le u<2x}\omega_u<x/w^{10}\) is absorbed by the class error
\(O(s/(Qw^{10}))\) in the sum of weights on that class.
Lifting \([x,2x)\) back to the original interval changes \(O(1)\)
terms at either end per class. Even after division by the class lower-bound
coefficient \(\gg_m(\log s)^{-k}\), the cost
\(O_m(M^2(\log s)^k)\) fits the same error. Also \(x\ge\sqrt{s}\)
eventually, which permits the stated halving of the exponent.

Finally every nontrivial character modulo \(Q\) averages over
\(\mathcal C\) with absolute value at most \(k/(w-k)\). By the Chinese
remainder theorem a local character of conductor divisible by \(\ell^2\)
sums to zero over the full lifts from \(\ell\). At prime conductor the
average is zero for \(\ell\mid W\), and otherwise has absolute value at
most \(k/(\ell-k)\) by deleting the \(k\) forbidden phases from a complete
sum. At least one local character is nontrivial. Since \(s\ge2Q^2\)
eventually, Lemma~7.4 of \cite{ms} sums the class lower bounds at cost
\(O_k(M^2s/(w-k)+QM^2\sqrt s)\), in addition to \(O_m(s/w^{10})\).
Since \(Q\le(\log s)^B\), these errors give the asserted bound uniformly
in the test and the intercepts once \(s\) is large after \(m,M,w\).


\clearpage
\begin{thebibliography}{99}
\raggedright
\bibitem{ak} M.~Akeno,
\emph{Small gaps between Goldbach primes},
\href{https://arxiv.org/abs/2508.02769v3}{arXiv:2508.02769v3} (2025).

\bibitem{aklevel} M.~Akeno,
\emph{On the level of distribution of Goldbach primes and its applications},
\href{https://arxiv.org/abs/2606.29559}{arXiv:2606.29559} (2026).

\bibitem{allouch} Y.~Allouch,
\emph{The constant in Theorem 1.3 of Akeno's Small gaps between Goldbach primes
can be taken to be 35,910}, preprint, Zenodo (2026),
\href{https://doi.org/10.5281/zenodo.24513550}{doi:10.5281/zenodo.24513550}.

\bibitem{as} A.~Alsetri and X.~Shao,
\emph{Density versions of the binary Goldbach problem},
\href{https://doi.org/10.4064/aa240615-19-9}{Acta Arith. \textbf{218} (2025), 285--295}.

\bibitem{bst} P.-Y.~Bienvenu, X.~Shao and J.~Ter\"av\"ainen,
\emph{A transference principle for systems of linear equations, and applications
to almost twin primes},
\href{https://doi.org/10.2140/ant.2023.17.497}{Algebra Number Theory
\textbf{17} (2023), 497--539}, \href{https://arxiv.org/abs/2106.09001}{arXiv:2106.09001}.

\bibitem{gt} B.~Green and T.~Tao,
\emph{Restriction theory of the Selberg sieve, with applications},
\href{https://doi.org/10.5802/jtnb.538}{J. Th\'eor. Nombres Bordeaux
\textbf{18} (2006), 147--182}.

\bibitem{grt} L.~Grimmelt and J.~Ter\"av\"ainen,
\emph{The exceptional set in Goldbach's problem with almost twin primes},
\href{https://arxiv.org/abs/2207.08805}{arXiv:2207.08805} (2022).

\bibitem{ms} K.~Matom\"aki and X.~Shao,
\emph{Vinogradov's three primes theorem with almost twin primes},
\href{https://doi.org/10.1112/S0010437X17007072}{Compos. Math.
\textbf{153} (2017), 1220--1256}.

\bibitem{may} J.~Maynard,
\emph{Dense clusters of primes in subsets},
\href{https://doi.org/10.1112/S0010437X16007296}{Compos. Math.
\textbf{152} (2016), 1517--1554}.

\bibitem{pintz} J.~Pintz,
\emph{Polignac numbers, conjectures of Erd\H{o}s on gaps between primes,
arithmetic progressions in primes, and the bounded gap conjecture},
\href{https://arxiv.org/abs/1305.6289}{arXiv:1305.6289} (2013).

\bibitem{quiroga} M.~Quiroga,
\emph{Goldbach representations with a summand in a bounded prime cluster},
preprint, Zenodo (2026),
\href{https://doi.org/10.5281/zenodo.23101290}{doi:10.5281/zenodo.23101290}.

\bibitem{capture} M.~Quiroga,
\emph{Bounded-error Goldbach capture by Maynard prime clusters},
preprint, Zenodo (2026),
\href{https://doi.org/10.5281/zenodo.23110685}{doi:10.5281/zenodo.23110685}.

\bibitem{ramsey} F.~P.~Ramsey,
\emph{On a problem of formal logic},
\href{https://doi.org/10.1112/plms/s2-30.1.264}{Proc. London Math. Soc. (2)
\textbf{30} (1930), 264--286}.

\bibitem{ter} J.~Ter\"av\"ainen,
\emph{The Goldbach problem for primes that are sums of two squares plus one},
\href{https://arxiv.org/abs/1611.08585}{Mathematika \textbf{64} (2018), 20--70}.
\end{thebibliography}
\end{document}